\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\PassOptionsToPackage{hyphens}{url}\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\SDS}{\mathrm{SDS}}
\newcommand{\Tr}{\operatorname{Tr}}

\title[Two notes on signed difference sets]{Two notes on signed difference sets: a dual hyperoval family and sets with two zeros}
\author{A. J. Johnson}
\date{7 December 2026; version 1.1 of the same date; revision 1.2 of 11 December 2026, version 1.3 of 14 December 2026 (revision/REVISIONS.md). Preprint, not peer reviewed. Machine-drafted: no human has checked
the argument or the programs.}

\begin{document}
\sloppy

\begin{abstract}
A signed difference set $\SDS(v,k,\lambda)$ in a finite abelian group $G$ of order $v$ is an element
$D\in\Z[G]$ with coefficients in $\{0,\pm1\}$, $k$ of them nonzero, such that
$DD^{(-1)}=(k-\lambda)+\lambda G$. We record two results. First, half the signed sum of the
$q+1$ lines of a dual hyperoval of $AG(2,q)$, $q=2^a$, is an $\SDS(q^2,q^2/4+m(m+1),m(m+1))$ in
$C_2^{2a}$ for every choice of the signs, which gives every $0\le m\le q/2$ (earlier cases include
$m\in\{0,q/2-2,q/2-1,q/2\}$ in range and $(q,m)=(8,1)$). With a perfect ternary
array disjoint from all lines, the standard doubling gives
$\SDS(2q^2,q^2+2m(m+1),2m(m+1))$ in $C_2^{2a+1}$ for $q\ge8$. The first statement is proved in
Lean~4 with Mathlib for every $a$ and $m$. Second, an $\SDS(v,v-2,\lambda)$ in an abelian group
with $v\ge4$ forces $\lambda=0$, $v=4j^2+2$, $G\cong C_2\times U$, and a skew-supported weighing matrix of
weight $j^2$ on $U$ whose support is fixed by multiplication by $(-1)^j2$. Both results were
produced by a machine; no person has checked the mathematics.
\end{abstract}

\maketitle

\noindent\textit{Status.} Machine-written preprint. No human has read the proofs. The Lean proof of
Theorem~\ref{thm:A} is checked by the Lean kernel (no \texttt{sorry}, no \texttt{native\_decide});
everything else is a written proof plus the computations of Section~\ref{sec:comp}. Labels on
prior work (Section~\ref{sec:lit}) record what was found in the sources read, nothing more.

At $(q,m)=(8,1)$ the parameters $\SDS(64,18,2)$ in $C_2^6$ already occur in
Gokanakonda~\cite[Theorem~2.2 and Section~4.1]{Gokanakonda2026} over $\F_4^3$.
Machina Mathematica~\cite{Machina2026} also records the family containing these parameters.
The order of the two public records is uncertain~\cite{Dataset112}.
This version corrects the account of earlier work in versions 1.0 to 1.2
of this note~\cite{EarlierNotes}.

\section{Definitions}

Let $G$ be a finite abelian group, written additively, and $d:G\to\{-1,0,1\}$. Put
$C_d(t)=\sum_{x\in G}d(x)d(x-t)$. Following Gordon~\cite{Gordon2023}, $d$ (or $D=\sum d(x)x$) is
an $\SDS(v,k,\lambda)$ if $|G|=v$, $|\{x:d(x)\ne0\}|=k$, $C_d(0)=k$ and $C_d(t)=\lambda$ for all
$t\ne0$; then $n=k-\lambda$ and, with $s=\sum_xd(x)$, $s^2=k+\lambda(v-1)$. The case $\lambda=0$ is
a group-developed weighing matrix $W(v,k)$. This is the clause list of the definition
\texttt{IsSDS} used by the Lean files.

\section{The dual hyperoval family}\label{sec:A}

\begin{theorem}\label{thm:A}
Let $q\ge2$, $G$ an abelian group of order $q^2$ and $T_0,\dots,T_q$ subgroups of order $q$ with
$T_i\cap T_j=0$ for $i\ne j$. Let $c_i\in G$ and $L_i=c_i+T_i$, and assume every $x\in G$ lies on
$0$ or $2$ of the $L_i$. For $\varepsilon_i\in\{\pm1\}$ put $s=\sum_i\varepsilon_i$ and
\[Y=\tfrac12\sum_{i=0}^{q}\varepsilon_i1_{L_i}.\]
Then $Y$ is $\{0,\pm1\}$-valued, $4C_Y(t)=s^2-1$ for $t\ne0$ and $4C_Y(0)=q^2+s^2-1$. Hence $Y$ is an
$\SDS(q^2,\frac{q^2+s^2-1}4,\frac{s^2-1}4)$.
\end{theorem}

\begin{proof}
Ternary: a point on no line has $Y=0$, a point on $L_i$ and $L_j$ has
$Y=(\varepsilon_i+\varepsilon_j)/2$. Let $A=2Y$. Then
$C_A(t)=\sum_{i,j}\varepsilon_i\varepsilon_jN_{ij}(t)$ with
$N_{ij}(t)=|L_i\cap(L_j+t)|$. For $i\ne j$ the map $T_i\times T_j\to G$, $(a,b)\mapsto a-b$, is
injective because $T_i\cap T_j=0$, hence bijective by counting, so $N_{ij}(t)=1$ for every $t$.
For $i=j$, $N_{ii}(t)=q$ if $t\in T_i$ and $0$ otherwise. The sets $T_i\setminus0$ are disjoint
and have $(q+1)(q-1)=q^2-1$ elements in all, so they partition $G\setminus0$: a nonzero $t$ lies
in exactly one $T_i$. Therefore
\[C_A(t)=\sum_{i,j}\varepsilon_i\varepsilon_j+\sum_i\bigl(qN'_i(t)-1\bigr)
=s^2-(q+1)+q\,\#\{i:t\in T_i\},\]
with $N'_i(t)=[t\in T_i]$, which is $s^2-1$ for $t\ne0$ and $s^2+q^2-1$ for $t=0$, and
$C_A=4C_Y$. The weight equals $C_Y(0)$ because $Y$ is ternary.
\end{proof}

The hypothesis that every point is on $0$ or $2$ lines is used only for ternarity. It forces
$q$ even: $C_Y(t)$ is an integer, so $s^2\equiv1\pmod4$ and $s$ is odd, and $s$ is a sum of
$q+1$ signs, and with $s=q+1-2r$ ($r$ signs $-1$) Theorem~\ref{thm:A} gives $m=q/2-r$ for
$r\le q/2$, and $-Y$ with $m=r-q/2-1$ for $r>q/2$. In the elementary abelian case the hypotheses
say that $L_0,\dots,L_q$ together with the line at infinity form a dual hyperoval of the
translation plane of the spread $\{T_i\}$. Explicitly, with $r$ lines negative,
$P=\{L_i\cap L_j:\varepsilon_i=\varepsilon_j=1\}$ and $N=\{L_i\cap L_j:\varepsilon_i=\varepsilon_j=-1\}$,
$|P|=\binom{q+1-r}2$, $|N|=\binom r2$.

\begin{corollary}[dual conic]\label{cor:conic}
Let $F$ be a finite field of characteristic $2$, $|F|=q$, $G=F^2$, and
$L_t=\{(x,tx+t^2)\}$ for $t\in F$, $L_\infty=\{(0,y)\}$. These lines satisfy the hypotheses of
Theorem~\ref{thm:A}. Hence for every $a\ge1$ and $0\le m\le2^{a-1}$ there is an
$\SDS(4^a,\,4^{a-1}+m(m+1),\,m(m+1))$ in $C_2^{2a}$, and every choice of $2^{a-1}-m$ negative
lines gives one.
\end{corollary}

\noindent Existence of these parameters is known for $m=0$ (trivially, Section~\ref{sec:lit}),
$m=q/2-2$ (He and Wu~\cite[Thm.~5.3]{HeWu2026}) and $m\in\{q/2-1,q/2\}$ (Hadamard difference
sets), whenever these indices are in range. The interior range $1\le m\le q/2-3$
includes $(8,1)$ above~\cite{Gokanakonda2026,Machina2026} and the five $q=16$ cases
$m=1,\ldots,5$ in the dataset~\cite{Dataset112}. Outside this series, we found no construction
covering that entire range in the sources read.

\begin{proof}
The directions are $T_t=\{(x,tx)\}$ and $T_\infty=\{(0,y)\}$, each of order $q$, and
$L_t=(0,t^2)+T_t$. They form a spread: $(x,tx)=(x,t'x)$ with $t\ne t'$ forces $x=0$, and
$(0,y)\in T_t$ forces $y=0$. The point $(x,y)$ is on
$L_t$ iff $t^2+xt=y$. If $x\ne0$ and $t_0$ is a root, the roots are exactly $t_0$ and $t_0+x$, since
$t^2+xt-(t_0^2+xt_0)=(t-t_0)(t+t_0+x)$, and $t_0+x\ne t_0$; so there are $0$ or $2$ lines. If
$x=0$, the point is on $L_\infty$ and on $L_t$ for the unique square root $t$ of $y$ (squaring is a
bijection of $F$). Take $F=\mathrm{GF}(2^a)$ and $s=2m+1$.
\end{proof}

\noindent\textit{Lean.} \texttt{lean/SDSFam/Hyperoval.lean} proves Theorem~\ref{thm:A}
(\texttt{isSDS\_halfSum}) for any finite abelian group, and \texttt{lean/SDSFam/Conic.lean} proves
Corollary~\ref{cor:conic} for every sign pattern (\texttt{isSDS\_any\_signs}) and the statement
\[\begin{gathered}\forall b\,m,\ m\le2^b\Rightarrow\exists d:\mathrm{GF}(2^{b+1})^2\to\Z,\\
\texttt{IsSDS}\,(4^{b+1})\,(4^b+m(m+1))\,(m(m+1))\,d\end{gathered}\]
(\texttt{spread\_family}). \texttt{IsSDS} is a byte copy of the definition of the Lean companion of the
dataset (SHA-256 \texttt{29a32dcc\ldots27}). The axioms printed are \texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}.

\subsection{Examples and counts}
For $q=4$, $F=\{0,1,\omega,\omega^2\}$, take $L_0,L_1$ negative ($r=2$, $m=0$). Then
$N=\{L_0\cap L_1\}=\{(1,0)\}$ and $P=\{(1,1),(0,\omega),(0,\omega^2)\}$ (the meets of $L_\omega$,
$L_{\omega^2}$, $L_\infty$), an $\SDS(16,4,0)$, i.e.\ a group-developed $W(16,4)$ over $C_2^4$.
With $L_\infty$ alone negative one gets $(16,6,2)$ with $N=\emptyset$, and with no negative
line the Hadamard difference set $(16,10,6)$. In general the number of sign patterns giving
$\pm Y$ with a given $m$ is $\binom{q+1}{q/2-m}+\binom{q+1}{q/2+m+1}=2\binom{q+1}{q/2-m}$:
\begin{center}\small
\begin{tabular}{rl}
\toprule
$q$ & patterns for $m=0,1,\dots,q/2$\\\midrule
4 & 20, 10, 2\\
8 & 252, 168, 72, 18, 2\\
16 & 48620, 38896, 24752, 12376, 4760, 1360, 272, 34, 2\\
\bottomrule
\end{tabular}
\end{center}
All $2^{q+1}$ patterns for $q=4,8,16$ were checked from the definition, and the table was
recounted (Section~\ref{sec:comp}, claims C02 and C03).
Equivalence among them was not tested.

\begin{remark}[Walsh form]\label{rem:walsh}
Let $\hat Y(g)=\sum_xY(x)(-1)^{\langle g,x\rangle}$ on $G=\F_2^{2a}$. By Theorem~\ref{thm:A},
$\hat Y(g)^2=n=q^2/4$ for $g\ne0$ and $\hat Y(0)=qs/2=q(2m+1)/2$. Write
$\hat Y(g)=\frac q2(-1)^{f(g)}$ for $g\ne0$ and put $f(0)=0$. Fourier inversion,
$q^2Y(x)=\hat Y(0)+\frac q2\bigl(W_f(x)-1\bigr)$ with $W_f(x)=\sum_g(-1)^{f(g)+\langle g,x\rangle}$,
gives $W_f(x)=2qY(x)-2m$, so the Walsh values of $f$ lie in $\{-2m,\,-2m\pm2q\}$. Conversely,
if a Boolean function $f$ on $\F_2^{2a}$ with $f(0)=0$ has all its Walsh values in
$\{-2m,-2m\pm2q\}$, then $Y=(W_f+2m)/(2q)$ is $\{0,\pm1\}$-valued, $\hat Y(g)=\frac q2(-1)^{f(g)}$
for $g\ne0$ and $\hat Y(0)=q(2m+1)/2$, and Fourier inversion gives
$C_Y(t)=\bigl(\hat Y(0)^2-q^2/4\bigr)/q^2=m(m+1)$ for $t\ne0$: $Y$ is an
$\SDS(q^2,q^2/4+m(m+1),m(m+1))$. At $m=0$ the spectrum is $\{0,\pm2q\}$ (semi-bent), the case
treated by Carlet and Mesnager~\cite{CarletMesnager2012}; for $0<m<q/2$ the spectrum is not
symmetric, and we found no treatment of such spectra in the sources read. (A decomposition of
$f$ through the Niho function of the line oval of~\cite{Abdukhalikov2017}, used in
Section~\ref{sec:lit} to compare with~\cite{CarletMesnager2012}, is not proved here and is not
used.)
\end{remark}

\subsection{The doubled family}

\begin{lemma}[doubling]\label{lem:S}
Let $K$ be an elementary abelian $2$-group, $Y,s:K\to\{0,\pm1\}$ with disjoint supports, $Y$ an
$\SDS$ with $n=r^2$, and $|\hat s(g)|=r$ for every $g$ (a perfect ternary
array). Then $D(x,\tau)=Y(x)+(-1)^\tau s(x)$ on $K\times C_2$ is an
$\SDS(2|K|,\,2(|\mathrm{supp}\,Y|+|\mathrm{supp}\,s|),\,2\lambda_Y)$ with $n=4r^2$.
\end{lemma}

\begin{proof}
In $\Z[K\times C_2]$ with $C_2=\langle h\rangle$, $D=Y(1+h)+s(1-h)$. As $(1+h)(1-h)=0$,
$(1+h)^2=2(1+h)$, $(1-h)^2=2(1-h)$, and $ss^{(-1)}=r^2$ (the hypothesis on $\hat s$, by Fourier
inversion), $DD^{(-1)}=2(r^2+\lambda_YK)(1+h)+2r^2(1-h)=4r^2+2\lambda_Y(K\times C_2)$. $D$ is
ternary because the supports of $Y$ and $s$ are disjoint.
\end{proof}

This is the patching construction of Arasu and Hollon~\cite[Theorem~3.8]{ArasuHollon2013} with
one weighing matrix replaced by a signed set; for $\lambda\ne0$ it is idea I21 of
solverz~\cite{Solverz2026}, and it is Theorem~DB of~\cite{P2b}. The short proof is included
for completeness; the lemma is not claimed.

\begin{theorem}\label{thm:B}
Let $q=2^a\ge8$ and $F=\mathrm{GF}(q)$. Partition $F$ into $q/2$ pairs $\{p_j,p_j+d_j\}$ with
pairwise distinct $d_j$ (for instance: $H_0=\ker\Tr$, $\rho$ with $\Tr\rho=1$, an $\F_2$-linear
$\theta$ of $H_0$ with $\theta$ and $1+\theta$ invertible, pairs $\{z,\rho+\theta z\}$, $z\in H_0$;
such $\theta$ exists since $\dim H_0\ge2$). Put $x_j=d_j^{-1/2}$ and
\[s(x_j,y)=(-1)^{\Tr(p_jy)}[\Tr(d_jy)=1],\qquad s=0\text{ on the other columns.}\]
Then $s$ is a perfect ternary array ($|\hat s|\equiv q/2$), its support is on no line of
Corollary~\ref{cor:conic}, and for every sign pattern $D=Y+(-1)^\tau s$ is an
$\SDS(2q^2,q^2+2m(m+1),2m(m+1))$ in $C_2^{2a+1}$.
\end{theorem}

\begin{proof}
The $x_j$ are nonzero and pairwise distinct because the $d_j$ are and squaring is a bijection
of $F$. The characters of $F^2$ are $(x,y)\mapsto(-1)^{\Tr(xu+yw)}$, $(u,w)\in F^2$, since the
trace form is nondegenerate. With this pairing, and $[\Tr(d_jy)=1]=\frac12\bigl(1-(-1)^{\Tr(d_jy)}\bigr)$,
$\hat s(u,w)=\sum_j(-1)^{\Tr(x_ju)}\sum_{\Tr(d_jy)=1}(-1)^{\Tr((p_j+w)y)}
=\frac q2\sum_j(-1)^{\Tr(x_ju)}([w=p_j]-[w=p_j+d_j])$, and each $w$ lies in exactly one pair.
A point $(x,y)$ with $x\ne0$ is on some $L_t$ iff $t^2+xt+y=0$ has a root, iff
$\Tr(y/x^2)=0$; on the support of $s$, $y/x_j^2=d_jy$ has trace $1$. Lemma~\ref{lem:S} with
$r=q/2$ finishes. The differences $\rho+(1+\theta)z$ are distinct because $1+\theta$ is injective,
and the second members $\rho+\theta z$ fill $\rho+H_0$ because $\theta$ is.
\end{proof}

\section{Sets with exactly two zeros}\label{sec:S2}

\begin{theorem}\label{thm:S2}
Let $D$ be an $\SDS(v,v-2,\lambda)$ in an abelian group $G$, $v\ge4$. Then:
\begin{enumerate}
\item[(a)] the two zeros differ by an involution $h$, $h$ is the only involution of $G$ and
$G=\langle h\rangle\times U$ with $|U|=u$ odd;
\item[(b)] $\lambda=0$, so $v-2=n=4j^2$ and $u=2j^2+1$;
\item[(c)] after a translation the zeros are $0,h$; writing $D=D_0+hD_1$ with
$D_0,D_1\in\Z[U]$, the element $F=(D_0+D_1)/2$ has coefficients in $\{0,\pm1\}$,
$FF^{(-1)}=j^2$, and its support $S$ satisfies $S\sqcup(-S)=U\setminus0$;
\item[(d)] $2S=S$ if $j$ is even and $2S=-S$ if $j$ is odd; so for every prime $p\mid u$ the
multiplicative order of $(-1)^j2$ modulo $p$ is odd;
\item[(e)] conversely, any $F\in\Z[U]$ with coefficients in $\{0,\pm1\}$, $FF^{(-1)}=(u-1)/2$
and $\mathrm{supp}F\sqcup-\mathrm{supp}F=U\setminus0$ gives the $\SDS(2u,2u-2,0)$
$D=(F+F^{(-1)})+h(F-F^{(-1)})$ in $C_2\times U$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $Z$ be the set of the two zeros, $N$ the negative part, $t=\sum d(x)\ge0$ (replace $D$ by
$-D$), $\mu=v-2t+\lambda$, and $a_g=|Z\cap(Z+g)|$. The element $X=G-D=Z+2N$ satisfies
$XX^{(-1)}=n+\mu G$ (expand). Reducing $XX^{(-1)}=ZZ^{(-1)}+2(ZN^{(-1)}+NZ^{(-1)})+4NN^{(-1)}$
modulo $2$ gives $a_g\equiv\mu\pmod2$ for $g\ne0$; at $g\ne0$ the coefficient is
\[(XX^{(-1)})(g)=a_g+2\bigl(|N\cap(Z-g)|+|N\cap(Z+g)|\bigr)+4(NN^{(-1)})(g)=\mu,\]
and at an involution $g$ the two middle terms are equal ($Z-g=Z+g$), so $a_g\equiv\mu\pmod4$. These are the identities of the
modulo-$4$ lemma in the section on zeros of~\cite{P3}.

(a) Only the two differences $\pm(z_1-z_2)$ have $a_g>0$, and $v-1>2$, so $\mu$ is even and every
$a_g$ is even; hence $z_1-z_2=z_2-z_1=:h$ is an involution with $a_h=2$, so $\mu\equiv2\pmod4$.
Any other involution $g$ has $a_g=0\not\equiv2$. If $2g=h$, then $Z-g=Z+g=\{g,-g\}$ (translate so
$Z=\{0,h\}$) and the coefficient of $XX^{(-1)}$ at $g$ is $0+4|N\cap\{g,-g\}|+4(NN^{(-1)})(g)
\equiv0\not\equiv2\pmod4$. If the Sylow $2$-subgroup had order at least $4$ it would, having a
unique involution, be cyclic and contain an element $g$ of order $4$ with $2g=h$, which was just
ruled out. So the Sylow $2$-subgroup is $\langle h\rangle$.

(b, c) For $x\in U\setminus0$ both $D_0(x),D_1(x)$ are $\pm1$, and $D_0(0)=D_1(0)=0$, so
$F=(D_0+D_1)/2$ and $F_2=(D_0-D_1)/2$ have coefficients in $\{0,\pm1\}$, with disjoint supports
whose union is $U\setminus0$. Comparing the two cosets of $U$ in $DD^{(-1)}=n+\lambda G$:
$D_0D_0^{(-1)}+D_1D_1^{(-1)}=n+\lambda U$ and $D_0D_1^{(-1)}+D_1D_0^{(-1)}=\lambda U$. Hence
$4FF^{(-1)}=n+2\lambda U$ and $4F_2F_2^{(-1)}=n$. At $g\notin\{0,h\}$ the coefficient of
$XX^{(-1)}$ modulo $4$ reads $|N\cap\{g,g+h\}|+|N\cap\{-g,-g+h\}|\equiv1\pmod2$. If $c_x$ is the
number of negatives in $\{x,x+h\}$ then $F(x)=1-c_x$, so exactly one of $F(x),F(-x)$ is zero:
$|S|=(u-1)/2$ and $\mathrm{supp}F_2=-S$. The identity coefficients give
$4|S|=n+2\lambda$ and $4|S|=n$, so $\lambda=0$. Then $n=k=4|S|$, and $s^2=k+\lambda(v-1)$ gives $t^2=4|S|$, so $t$ is even,
$|S|=(t/2)^2=:j^2$ and $n=4j^2$.

(d) Modulo $2$, $F\equiv S$ and $F^{(-1)}\equiv-S=U+1+S$ in $\F_2[U]$, so
$S^2+S=j^2(1+U)$ (using $|S|=j^2$). In $\F_2[U]$, $S^2$ is the image of $S$ under $x\mapsto2x$.
So $2S=S$ for $j$ even and $2S=U+1+S=-S$ for $j$ odd. Thus $S$ is a union of orbits of
$c=(-1)^j2$. Let $p\mid u$ be prime. The units modulo $p$ form a cyclic group, so the subgroup
$\langle c\bmod p\rangle$ contains $-1$ exactly when its order is even. In that case take
$x\in U$ of order $p$ with $x\in S$ (replace $x$ by $-x$): a power of $c$ maps $x$ to $-x$, so
$-x\in S$, a contradiction.

(e) $F$ and $F^{(-1)}$ have disjoint supports covering $U\setminus0$, so $D$ is ternary with zeros
$0,h$; $D_0D_0^{(-1)}+D_1D_1^{(-1)}=4FF^{(-1)}=2u-2$ and $D_0D_1^{(-1)}+D_1D_0^{(-1)}=0$.
\end{proof}

\begin{corollary}\label{cor:S2}
For $v\ge4$, no $\SDS(v,v-2,\lambda)$ with $\lambda\ne0$ exists in any abelian group (for $v=2,3$
the only words with two zeros have correlation $0$, so $\lambda=0$ there as well). For $j$ even and
$3\nmid j$ no group-developed $W(4j^2+2,4j^2)$ exists over an abelian group ($3\mid u$ and $2$ has
order $2$ modulo $3$). For $j=1$ the sets in $C_6$ exist; for $j=2$ none exists (by (d), and by
the exhaustive search below).
\end{corollary}

\section{Computations}\label{sec:comp}

All programs are in \texttt{code/} and were written for this note from the statements alone; they
share no code with the earlier workspace verifiers. ``From the definition'' means the
autocorrelation $C_d(t)$ summed directly over the group, with exact integers, and no transform.
\begin{itemize}
\item \texttt{family\_a.py --run --qmax 64}: Corollary~\ref{cor:conic} for $q=4,\dots,64$, every
$0\le m\le q/2$, every exponent $i<a$ with $\gcd(i,a)=1$ in $L_t:y=tx+t^{2^i}$ (translation dual
hyperovals: $t\mapsto t^{2^i}+xt$ is additive with kernel of order $2$, so Theorem~\ref{thm:A}
applies), two sign choices per $m$: 330 sets $Y$, all pass. The doubled sets of Theorem~\ref{thm:B}
for $q=8,\dots,64$ ($i=1$): 128 sets $D$ up to $v=8192$, all pass. The pair partition is found
by a depth-first search, not by the formula above.
\item \texttt{family\_a.py --all-signs 16}: every sign pattern for $q=4,8,16$ ($32$, $512$,
$131{,}072$), both $Y$ and (for $q\ge8$) $D$: all pass.
\item \texttt{two\_holes.py --run --vmax 34} with \texttt{two\_holes.c}: every abelian group of
order $4\le v\le34$ (54 groups), every hole pair $\{0,h\}$, every sign pattern with the first free
entry $+1$ and an admissible coefficient sum ($345{,}446{,}405$ patterns tested from the
definition). Sets exist only in $C_6$ (with $\lambda=0$), as Theorem~\ref{thm:S2} predicts; for
$v=18$ (both groups) the $136{,}136$ admissible patterns per group give none. A pure Python
enumerator without the sum filter agrees on every group of order at most $10$.
\item \texttt{check\_claims.py --check} reruns every computational claim of this note (claims C01
to C09, including the counts above, the table of Section~\ref{sec:A}, the examples for $q=4$, the
invariant of Section~\ref{sec:lit} and the rows of Section~\ref{sec:rows}), compares each with the
printed number and with the receipt \texttt{data/claims-receipt.json}; about five minutes on one
core.
\end{itemize}
Controls: moving one element from $P$ to $N$, a wrong $\lambda$, a non-coprime exponent
($q=16$, $i=2$, three concurrent lines) and the missing pair partition at $q=4$ are all rejected
(\texttt{--self-test}, \texttt{pytest}).

\section{Prior work}\label{sec:lit}

Read for this note on 7 December 2026 (full text unless stated): Gordon~\cite{Gordon2023};
Abdukhalikov~\cite{Abdukhalikov2017}; Arasu and Hollon~\cite{ArasuHollon2013}; He, Chen and
Ge~\cite{HeChenGe2024}; He and Wu~\cite{HeWu2026}; Carlet and Mesnager~\cite{CarletMesnager2017};
Arasu, Gordon and Zhang~\cite{ArasuGordonZhang2021}; \"Ozden and Yayla~\cite{OzdenYayla2020}; the
ProofXiv preprint~\cite{ProofXivSmall} (TeX source). Abstract only: Carlet and
Mesnager~\cite{CarletMesnager2012}, Mesnager~\cite{Mesnager2013}, Li, He and Wang~\cite{LiHeWang2013}.
For version 1.3 we also read Gokanakonda's note~\cite{Gokanakonda2026}
(record dated 13 September 2026). We could not obtain the full texts of Arasu and
Dillon's \emph{Perfect Ternary Arrays} or Strassler's thesis.

Gokanakonda's Theorems~2.2 and~2.4 use projective hyperoval rays in $\F_Q^3$,
taking one negative ray or the complement of the rays with a negative origin.
These constructions differ from the affine half-sum here. Both have order $Q^3$
and $k-\lambda=Q^2$. For Theorem~\ref{thm:A}, matching these two quantities forces
$q=2Q$ and $Q=4$. The first family gives $(64,18,2)$ at $m=1$ here, while
$(64,46,30)$ would require $m=5>4$. For Theorem~\ref{thm:B} a match would force
$q=Q=2$, outside its range. The shared parameters imply no assertion about
equivalence of the sets.

\begin{center}\small
\begin{tabular}{p{0.36\textwidth}p{0.56\textwidth}}
\toprule
Statement & Label \\\midrule
Thm~\ref{thm:A}, $r=0$ ($m=q/2$) & known: Dillon's partial-spread parameters~\cite[Thm.~5.2.2]{Dillon1974} (cited from~\cite{E06}); $Y=1_{E(\mathcal O)}$, a Hadamard difference set (Kantor, as cited in~\cite{Abdukhalikov2017}); dual of a Niho bent function~\cite[Thms.~3.1, 4.6]{Abdukhalikov2017}. For the dual conic, $Y=1_{\{f=0\}}$ with $f(x,y)=\Tr(yx^{-2})$ ($x^{-2}:=0$ at $x=0$), a Maiorana-McFarland bent function (McFarland~\cite{McFarland1973}; Dillon's class $\mathcal M$~\cite{Dillon1974})\\
Thm~\ref{thm:A}, $r=1$ ($m=q/2-1$) & unsigned ($N=\emptyset$). For the dual conic, $Y=1_{\{g=0\}}$ with $g(x,y)=\Tr(yx^{-2})+[x=0]$, a Maiorana-McFarland bent function (McFarland~\cite{McFarland1973}; Dillon's class $\mathcal M$~\cite{Dillon1974}): follows from that class. For other dual hyperovals, Dillon's parameters only~\cite[Thm.~5.2.2]{Dillon1974} (cited from~\cite{E06}); equivalence not tested \\
Thm~\ref{thm:A}, $r=q/2$ ($m=0$) & special case of the semi-bent theorem of~\cite{CarletMesnager2012} (abstract only), after rewriting $\hat Y$ as $g+h$ with $h$ the Niho function and $g$ constant on spread elements. The parameters themselves exist trivially: a perfect binary array on a subgroup of index $4$ is an $\SDS(q^2,q^2/4,0)$ \\
Thm~\ref{thm:A}, $m=q/2-2$ & parameters of~\cite[Thm.~5.3]{HeWu2026} (a different construction; for $L_0,L_1$ negative the sets are not equivalent to He and Wu's at $q=8,16$: after moving the negative point to $0$ the support contains $0$, resp.\ $2$, subgroups of order $q$ (claim C07), against at least $3$, resp.\ $7$, for He and Wu's sets (that count is not recomputed here); other patterns not tested) \\
Thm~\ref{thm:A}, $1\le m\le q/2-3$ & Earlier parameters include $(8,1)$ in $(q,m)$ notation~\cite{Gokanakonda2026,Machina2026} and $q=16$~\cite{Dataset112}. The all-sign construction is close in method to~\cite{Abdukhalikov2017,CarletMesnager2012} \\
Lemma~\ref{lem:S} & known~\cite[Thm.~3.8]{ArasuHollon2013}, \cite{Solverz2026}; Theorem~DB of~\cite{P2b} \\
Thm~\ref{thm:B}, the array $s$ off every line & not found in the sources read \\
Thm~\ref{thm:S2}, parity step ($\lambda\equiv v$) & in~\cite[Prop.~5.1]{ProofXivSmall} \\
Thm~\ref{thm:S2}(a), (b): $\lambda=0$, $G=C_2\times U$ & not found; special cases: odd $v$, cyclic, $\lambda=0$ in~\cite{LiHeWang2013} (abstract only); $j=1,2,3,4$ with $\lambda=0$ (orders $6,18,38,66$) in~\cite[Thm.~4.1, Tables~2, 14]{ArasuHollon2013}; a congruence for $C_p^m$, $p$ odd, in~\cite[Thm.~4.7]{HeWu2026}; in any group of even order $k-\lambda$ is a square~\cite[Thm.~4.2]{HeWu2026}\\
Thm~\ref{thm:S2}(c)--(e) & not found in the sources read; weighing matrices with two zeros per row, without group development, in~\cite{GysinSeberry} (abstract read) and in an article of Craigen, DOI 10.1007/BF01388384, cited from~\cite{E06} and not read here \\
\bottomrule
\end{tabular}
\end{center}

An internal referee report of this project, written by a model of another family and not
published~\cite{E06}, agrees with both proofs (it
asked for the hypotheses $v\ge4$ and $q\ge2$ and a corrected weight in Lemma~\ref{lem:S}, all
applied here). It also reports computations (34 base and 31 doubled sets for $q\le32$, and a
search consistent with Theorem~\ref{thm:S2} over abelian types of order up to $300{,}000$ with one
case unresolved); those are not attached to this note and nothing here relies on them.

Overlap with this project's deposited preprints: P3~\cite{P3} contains the modulo-$4$ identities
used in the proof of Theorem~\ref{thm:S2} (the modulo-$4$ lemma of its section on zeros), applied to six zeros; P2b~\cite{P2b}
contains Lemma~\ref{lem:S} (Theorem~DB) and identifies He and Wu's $(64,22,6)$ as a union of
spread members minus the origin; P4~\cite{P4} credits the two-zero parity argument
to~\cite{ProofXivSmall}. None of P1 to P4 contains Theorem~\ref{thm:A}, Theorem~\ref{thm:B} or
Theorem~\ref{thm:S2}. Dataset~1.12~\cite{Dataset112} records the verdicts for the Open rows below.

\section{Rows of the La Jolla table}\label{sec:rows}

Against Gordon's table at commit \texttt{0363d5b8} (file \texttt{sds.json}, SHA-256 beginning
\texttt{2d1cbcc4}), computed by \texttt{code/table\_rows.py}:

\emph{Theorem~\ref{thm:A} and Theorem~\ref{thm:B}} touch 12 rows, all in elementary abelian
groups: $(64,18,2)$, $(128,68,4)$, $(128,76,12)$, $(128,88,24)$, $(128,104,40)$, $(256,66,2)$,
$(256,70,6)$, $(256,76,12)$, $(256,84,20)$, $(256,94,30)$ (Open in that table) and $(64,22,6)$,
$(256,106,42)$ (Yes, He and Wu). The other members ($\lambda=0$, $N=\emptyset$, or $v\ge512$) are not rows of
that table.

\emph{Theorem~\ref{thm:S2}} decides all 185 rows with $k=v-2$ (none has $\lambda=0$): 149 are No
and 36 Open. Of the 36, 27 have $v\not\equiv\lambda\pmod2$ and fall to the parity step; the other
nine are $(54,52,16)$ in all three groups of order $54$, $(138,136,72)$, $(182,180,144)$,
$(234,232,88)$ in $C_{234}$ and $C_3\times C_{78}$, $(390,388,192)$ and $(426,424,168)$. Most of
these were already excluded by other records of this project; the workspace note lists only
$(54,52,16)$ in $C_3\times C_3\times C_6$ as not otherwise decided at the time of that note. Dataset~1.12 records a set for each of the
10 spread-family rows and an exclusion for each of the 36 two-zero rows. The
accompanying \texttt{data/rows-v1.12.csv} gives the verdict and the dataset's
source attribution by key, including dates and the reported order of public records.
For $(64,18,2)$ these also include Bersenev's work~\cite{Alexbers,ProofXivSmall},
Schneider~\cite{Solverz2026}, snapss-dev~\cite{Snapss}, Dinkale~\cite{Dinkale}
and Stapleton~\cite{Stapleton}. For $(128,68,4)$ the register credits
Schneider~\cite{Solverz2026} first. All 46 verdicts occur in the first
dataset~\cite{DatasetOne}. For the order-256 interior cases the register also
lists Schneider~\cite{SchneiderDeposit} and, for weights 66, 70 and 76,
Stapleton~\cite{Stapleton2}. For the parity obstruction compare also
Schneider~\cite[Theorem z11]{SchneiderCount} and~\cite{ProofXivParity}.
For the two-zero cases the register includes earlier
criteria~\cite{Schmidt2001,LeungSchmidt2005,Gokanakonda2026} and individual
records~\cite{GordonTable11,Farev,Masselot,Alexbers,Solverz2026,Snapss,ProofXivSmall,ProofXivParity,Cofactors,Dinkale,Stapleton2}.
These credits concern individual cases. The dates and scope of each are given
by key in~\cite{Dataset112}.

\section{Limitations}

\begin{itemize}
\item No person has read the proofs. One critic of the same model family read the workspace
versions; this note's referee pass is by the same model family.
\item The $m=0$ verdict rests on abstracts of~\cite{CarletMesnager2012,Mesnager2013}. Arasu and Dillon's paper and Strassler's thesis were unavailable in full. The Boolean-function literature on spectra
$\{c,c\pm2q\}$ with $c\ne0$ was searched by phrase only.
\item Equivalence between the sets of Theorem~\ref{thm:A} for different sign patterns was not
tested; with He and Wu's sets at $m=q/2-2$ it fails for one pattern at $q=8,16$ (an invariant
count), other patterns not tested.
\item Theorem~\ref{thm:B} is not in Lean; neither is Theorem~\ref{thm:S2}. The exhaustive search
for two zeros stops at $v=34$. Beyond it, (d) decides $v=66$ and $v=102$ (it also decides
$v=18$, Corollary~\ref{cor:S2}); $v=38$ ($u=19$) is not decided by (d).
\item Nothing here changes the status of a table row that already had a set in this project.
\end{itemize}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}